\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,mathtools,booktabs,xcolor}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.7in,centering,headsep=18pt]{geometry}
\definecolor{ink}{HTML}{184F56}
\usepackage[colorlinks=true,allcolors=ink,pdfauthor={Dev Pratap Singh},pdftitle={Monochromatic progressions in automatic words}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\N}{\mathbb N_0}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{A_w}
\newcommand{\D}{\mathcal D}
\newcommand{\val}[1]{[#1]_q}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\lbl}[1]{\smallskip\noindent\textbf{#1.}\enspace}
\title[Monochromatic progressions in automatic words]{Monochromatic progressions in automatic words}
\author{Dev Pratap Singh}
\date{27 December 2026\quad$\cdot$\quad Working paper}
\begin{document}

\begin{abstract}
For an automatic word $w$, let $A_w(d)$ be the supremum of the lengths
of its monochromatic arithmetic progressions of step $d$.
We prove that $A_w(d)\ge c d^\alpha$ for infinitely many $d$, for
some $c,\alpha>0$. If each $A_w(d)$ is finite, we give a polynomial
upper bound. In a prime-power base its exponent is the maximum output
multiplicity on minimum images of the automaton. In particular, uncoded
fixed points of prime-power length then satisfy a linear upper bound.
For the six-letter substitution in the outlook of Aedo, Grimm, Ma\~nibo,
Nagai and Staynova we determine the exact maximum at difference $2^n+2$.
It is $2^{n-2}+3$ for every $n\ge7$.
\end{abstract}
\maketitle\enlargethispage{1\baselineskip}

\sect{The question}
For an infinite word $w\colon\N\to\mathcal A$ over a finite alphabet, put
\[
 \A(d)=\sup\{k\ge1:\ \exists a\ge0,\ w(a)=w(a+d)=\cdots=w(a+(k-1)d)\}.
\]
The starting point is unrestricted. An infinite supremum allows different
starts for different lengths. Erd\H{o}s problem~187 asks how fast these
lengths must grow along some sequence of steps for an arbitrary
two-coloring. The construction in Davis's collection \cite{Davis} exhibits a coloring with
$O(\log d/\log\log d)$ growth. We show that every automatic coloring
exceeds every subpolynomial bound along a subsequence. This leaves the
unrestricted rate problem open.

Aedo et al.\ \cite{Aedo} obtain polynomial subsequences for bijective
and spin substitutions under their respective hypotheses. In the
bijective case they give the group-exponent construction
\cite[Proposition~8 and Remark~9]{Aedo} and, for Abelian column groups,
upper bounds that are linear at prime-power length
\cite[Propositions~25 and~27]{Aedo}. Their Section~5 discusses the
obstacle when columns can merge letters. In their example the transition maps on six letters are singular,
and Figure~8 suggests large values at $d=2^n+2$. We recover permutations
by returning to the image of a word of minimum rank. Those same
permutations control how quickly reachable states spread across residue
classes. For the precise value in Figure~8 we use a separate argument
about binary carries.

Group extensions also occur in the structure theory of automatic
sequences \cite[Section~5]{BKM}. Exact lengths for other digital words,
including the Rudin--Shapiro word, are studied in \cite{Sob}. Our arguments
use elementary finite-state methods. The bounds refer to a chosen
presentation, so changing the automaton can change the exponents.

\newpage
\sect{Returning to a minimum image}
Fix a base $q\ge2$ and put $\D=\{0,\ldots,q-1\}$. A deterministic finite
automaton with output has states $Q$, initial state $p$, transitions
$s\mapsto sV$ on digit words $V$ read most significant digit first, and
output $\tau\colon Q\to\mathcal A$. For $n>0$, $w(n)$ is the output
after reading the canonical expansion of $n$. We can assign $w(0)$
separately. In what follows $Q$ denotes only the states reachable after a
prefix with nonzero first digit, a set closed under transitions. Write $\val{V}$ for the
value of a digit word, allowing zero padding inside a longer expansion.

Choose a word $U$, possibly empty, minimizing $|QU|$, and set
\[
       S=QU,\qquad r=|S|,\qquad u=|U|.
\]
For every digit word $V$, the set $S VU=Q U V U$ is contained in $S$ and
has at least $r$ elements by minimality. Hence $s\mapsto sVU$ permutes
$S$. Let $e$ be the least common multiple of the orders of these
permutations. In particular $e$ divides $\operatorname{lcm}(1,\ldots,r)$.

\begin{theorem}\label{thm:lower}
For each $m\ge1$ define
\[
 d_m=q^u\sum_{j=0}^{e-1} q^{j(m+u)} .
\]
Then $\A(d_m)\ge q^m$. If $e>1$, these steps strictly increase and
$\A(d_m)\gg_w d_m^{1/(e-1)}$. If $e=1$, then $\A(q^u)=\infty$.
\end{theorem}

\begin{proof}
Choose the prefix $1U$. For $0\le v<q^m$, let $V$ be its $m$-digit
representation, padded on the left. Every word
\[
                          1U(VU)^e
\]
ends at the state after $1U$, since the part in parentheses acts as a
permutation whose order divides $e$. Replacing all copies of $V$ by zeros
subtracts exactly $v d_m$ from its numerical value. Thus these $q^m$
integers form one monochromatic progression. For $e>1$, the largest
summand in $d_m$ is within a constant factor of the sum, which gives the
bound. For $e=1$ the same step works for arbitrarily large $m$.
\end{proof}

If $\A(d)=\infty$, taking every $j$th term shows that $\A(jd)=\infty$
for all positive $j$. Thus even the exceptional case in
Theorem~\ref{thm:lower} gives unbounded differences.

\lbl{Output multiplicity}For the upper bound define
\[
 \mu=\max_{\substack{R=QV,\ |R|=r\\c\in\mathcal A}}
                       |R\cap\tau^{-1}(c)|.
\]
If $\mu=r$, the corresponding suffix $V$ forces a constant output
after every positive prefix, giving $\A(q^{|V|})=\infty$. Consequently
$\mu\le r-1$ whenever all fixed-step maxima are finite. If distinct
states have distinct outputs, then $\mu=1$.

\newpage
\sect{Spreading across residues}
Fix $s\in S$ and let $B_i(x)=\{sV\in S:|V|=i,\ \val{V}\equiv x\pmod m\}$.
A sufficiently long stretch of digits either gives many states at each
residue or gives one common state on a subgroup.

\begin{lemma}\label{lem:spread}
Suppose $(m,q)=1$. There is a length
\[
 L\le (\mu+1)\lceil\log_q m\rceil+(2\mu+1)u+\mu
\]
at which one of the following holds.
\begin{enumerate}
\item Every $B_L(x)$ contains at least $\mu+1$ states.
\item There are $t\in S$ and $g\mid m$, with $g\le r$, such that
$t\in B_L(x)$ for all multiples $x$ of $g$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $m=1$ use the second alternative with $L=0$. Otherwise put
$f_i=\max_x|B_i(x)|$, $M=u+\lceil\log_q m\rceil$ and $b=u+1$.
Start at $i=0$, with $f_i=1$. From a maximizing residue append a length-$M$
word $VU$. We can reach every target residue because $\val{V}$ ranges over
representatives of all residues and $q^u$ is invertible. The states stay
distinct under this permutation of $S$. Thus
\[
                     |B_{i+M}(x)|\ge f_i\qquad\text{for every }x.
\]
If $f_i>\mu$, take $L=i+M$ and use the first alternative. Otherwise, if
$f_{i+M+b}>f_i$, replace $i$ by $i+M+b$ and repeat. At most $\mu$ such
replacements are possible. In the remaining case set $L=i+M$, so
$f_{L+b}\le f_i$. In each case $L\le\mu(M+b)+M$.

For $a=0,1$, write $\pi_a$ for the permutation of $S$ induced by $aU$.
Appending $aU$ sends residue $x$ to
$F_a(x)=q^b x+a q^u+\val{U}$. We have
\[
 \pi_a B_L(x)\subseteq B_{L+b}(F_a(x)).
\]
The left side has size at least $f_i$ and the right side has size at
most $f_i$. Equality for both choices of $a$ and
$F_0(x+q^{-1})=F_1(x)$ give
\[
               B_L(x+q^{-1})=\pi_0^{-1}\pi_1 B_L(x).
\]
Here the inverse is modulo $m$. Take $t\in B_L(0)$ and let $\ell\le r$ be
its cycle length under $\pi_0^{-1}\pi_1$. Then $t\in B_L(j\ell q^{-1})$
for every $j\ge0$. These residues form precisely the multiples of
$g=\gcd(\ell,m)$.
\end{proof}

The second part of each round uses only $0U$ and $1U$. This keeps the
cost per increase of $f_i$ to $\lceil\log_q m\rceil+O(1)$ digits.

\newpage
\sect{A uniform upper bound}
Write $d=bm$ where every prime factor of $b$ divides $q$ and $(m,q)=1$.
Put $h=\min\{j\ge0:b\mid q^j\}$.

\begin{theorem}\label{thm:up}
If $\A(d)<\infty$ for every $d\ge1$, then
\[
                    \A(d)\ll_w (q^h/b)\,m^\mu .
\]
The implied constant may depend on the chosen automaton.
\end{theorem}
\begin{proof}
For each suffix $W$ let $\tau_W(t)=\tau(tW)$. Only finitely many maps
occur. Choose one representative $W'$ for each map. There is a constant
$H$ with the following property. For any $t\in Q$, any such map,
$1\le g\le r$, any residue $y$ modulo $g$, and any $k\ge H$, the outputs
\[
               \tau_W(tZ),\quad |Z|=k,\quad \val{Z}\equiv y\pmod g
\]
include at least two colors. Indeed take any positive prefix reaching $t$
and append $Z W'$ to it. These indices form a progression of step
$gq^{|W'|}$ and length at least $\lfloor q^k/g\rfloor$. The assertion
follows by finiteness of the maxima for these finitely many steps.

Let $J$ be the length bound in Lemma~\ref{lem:spread}, and set
$N=u+J+H+h$. Consider any aligned block $[Pq^N,(P+1)q^N)$ with $P\ge1$,
and target any residue modulo $d$. Use the expansion of $P$ followed
by $U$, reaching some $s\in S$. Fix a final $h$-digit word $W$ matching
the target modulo $b$. This is possible since $b\mid q^h$. To hit the
target modulo $m$, the intervening $J+H$ digits need only have some
prescribed value $x$ modulo $m$, since $q^h$ is a unit there.

Apply the lemma at $s$. Write these digits as $VZ$ with $|V|=L$,
$|Z|=k=J+H-L\ge H$. In the first alternative fix $Z$ arbitrarily.
Choose $V$ at residue $q^{-k}(x-\val{Z})$ modulo $m$. The $\mu+1$
available states remain distinct after $ZW$ since $SZW$ has size $r$.
Their outputs cannot all agree by the definition of $\mu$.

In the second alternative choose two $Z$ of residue $x$ modulo $g$
giving different $\tau_W(tZ)$. For each one the required residue
$q^{-k}(x-\val{Z})$ is a multiple of $g$, so a corresponding $V$ reaches
$t$. For $m=1$ the residue condition is vacuous. Thus every target class
has two colors in every such block.

A monochromatic progression cannot span a complete positive-prefix block.
An interval of $2q^N$ consecutive nonnegative integers contains such a
block. Hence $\A(d)\le 1+2q^N/d\ll_w(q^h/b)m^\mu$.
\end{proof}

\newpage
\sect{Consequences and a finite test}
For a general base, $h\le\lceil\log_2 b\rceil$, and consequently
$q^h/b\le q b^{\log_2 q-1}$. Theorem~\ref{thm:up} is therefore polynomial
in $d$. If $q$ is a prime power, then $q^h/b\le q$. For a fixed point
of a constant-length substitution, take letters as states and the
successive columns as digit transitions. The output map is the identity.

\begin{corollary}
For an uncoded fixed point of a substitution of prime-power length, either
some fixed step admits arbitrarily long monochromatic progressions, or
$\A(d)=O_w(d)$ for every $d$. In the latter case, if $r=2$, then
$\limsup_{d\to\infty}\A(d)/d$ is positive and finite.
\end{corollary}
\begin{proof}
Here $\mu=1$. When $r=2$, the only possible exponents $e$ are $1$ and $2$.
Theorem~\ref{thm:lower} rules out $1$ under the finiteness hypothesis and
gives the matching subsequence for $2$.
\end{proof}

\lbl{Deciding the hypothesis}The first paragraph of the upper-bound
proof used only steps in the finite set
\[
          \mathcal T=\{gq^{|W'|}:1\le g\le r,\ W'
                          \text{ a representative of a suffix map}\}.
\]
Thus every $\A(d)$ is finite if and only if each $\A(D)$ for
$D\in\mathcal T$ is finite. The minimum rank and the suffix maps can be
found by enumerating the finite semigroup of digit transformations,
including the identity.

For completeness we describe the fixed-$D$ test. For $t\in Q$ and
$x\in\Z/D\Z$ let $C_i(t,x)$ be the set of outputs obtained after $i$
digits from $t$ with digit value $x$ modulo $D$. Initialize
$C_0(t,0)=\{\tau(t)\}$ and the other entries to the empty set. Splitting
off the first digit gives
\[
                C_{i+1}(t,x)=
          \bigcup_{a\in\D} C_i(ta,x-aq^i).
\]
The table together with $q^i\bmod D$ evolves deterministically on a
finite space, so its eventual cycle can be computed. A singleton entry
in that cycle gives $\A(D)=\infty$ by taking positive prefixes reaching
the indicated state and letting $i$ grow along the cycle. Conversely,
arbitrarily long step-$D$ progressions span aligned blocks of arbitrarily
large order. The occupied residue in each block gives a singleton for
that order, forcing a singleton on the cycle. This test concerns
arbitrarily long finite progressions. It does not require a common start.

\newpage
\sect{The six-letter example}\label{sec:six}
Let $w$ be either fixed point of the substitution in \cite[Section~5,
Eq.~(5)]{Aedo},
\[
 a\mapsto ad,\quad b\mapsto bc,\quad c\mapsto ea,\quad
 d\mapsto ab,\quad e\mapsto bf,\quad f\mapsto ba .
\]
Every letter is reachable from $a$ and can reach $a$, and $a$ has a
self-loop. The substitution is primitive. In particular the two fixed
points have the same factors, since every prefix of one occurs inside
an iterate of its seed, and that seed occurs in the other fixed point.
It suffices to work with the seed $a$.
The four pairs $\{a,b\},\{c,d\},\{a,e\},\{d,f\}$ are mapped among
themselves by both columns, with their two letters staying distinct.
The word $00$ has image $\{a,b\}$, hence $r=2$.

\begin{theorem}\label{thm:exact}
For either seed and every $n\ge7$,
\[
                       \boxed{\ \A(2^n+2)=2^{n-2}+3\ }.
\]
\end{theorem}

\lbl{Two signs}Define $X(t)$ to be $+1$ on letters $a,d$ and $-1$
elsewhere, and $Y(t)$ to be $+1$ on $a,c,f$ and $-1$ elsewhere, evaluated
at position $t$. Reading the two columns gives
\begin{equation}\label{eq:sign}
\begin{aligned}
 X(2t)&=X(t),& X(2t+1)&=Y(t),\\
 Y(2t)&=X(t),& Y(2t+1)&=-X(t).
\end{aligned}
\end{equation}
In particular $w(2t)=a$ exactly when $X(t)=+1$. Appending a zero to
the binary input maps $(X,Y)$ to $(X,X)$, and appending two ones negates
both signs. Starting at $(1,1)$, this gives
\[
                 X(t)=(-1)^{\sum_R\lfloor |R|/2\rfloor},
\]
where $R$ ranges over maximal runs of ones in the binary expansion of $t$.

Put $m=n-1$, $P=2^m$, $H=P/2$ and $E=P+1$, so the step is $2E$.
An odd-start progression of eight terms meets both $1$ and $3$ modulo
$8$. The possible letters there are respectively $\{c,d\}$ and
$\{a,b\}$. An even-start progression of eight terms meets $0$ modulo $4$
and $2$ modulo $16$, where the letters lie in $\{a,b\}$ and $\{a,e\}$.
These facts follow by reading the corresponding suffixes $001,011,00$
and $0010$ in the two columns. Thus every monochromatic run of at least
eight terms must consist of $a$'s at even indices. After halving the
indices we seek a run of $X=+1$ at step $E$.

\newpage
\sect{How a run can cross a binary boundary}
Two local restrictions follow from~\eqref{eq:sign}. Writing $A=X(v)$
and $B=Y(v)$ gives
\[
             (X(4v+i))_{i=0}^3=(A,A,B,-A).
\]
In particular the four entries starting at $8v$ have the form
$(C,C,C,-C)$.

\begin{lemma}\label{lem:matches}
Two identical length-$11$ factors of $X$ start at positions congruent
modulo $4$. No length-$9$ factor of $X$ is a factor of $Y$.
\end{lemma}
\begin{proof}
Every interval of length $11$ contains a four-term block beginning at
a multiple of $8$. A matching block cannot begin at $1$ modulo $4$,
where the first and third signs are opposite, or at $2$ modulo $4$,
where the third and fourth signs agree. Interchanging the two factors
excludes a displacement of $3$ modulo $4$.

In any nine consecutive entries of $X$ there are equal adjacent pairs
starting at both parities. Indeed among the eight possible starts there
is one each at $0$ and $1$ modulo $8$. In $Y$ every even-start pair is
opposite.
\end{proof}

\lbl{Block decomposition}Write a halved index uniquely as
$Pz+tE=P(z+t)+t$, with $0\le t<P$. As the run advances, $t$ increases
by one, wrapping to zero and increasing $z$ by $E$ on each wrap. At
nonnegative indices the leading bits represent $z+t\ge0$. The low
$m$ bits represent $t$. The run formula for $X$ gives
\begin{equation}\label{eq:halves}
 X(Pz+tE)=
 \begin{cases}
 X(z+t)X(t),&0\le t<H,\\
 Y(z+t)X(t-H),&H\le t<3P/4.
 \end{cases}
\end{equation}
In the first range the low word begins with $0$. In the second it begins
with $10$, which sends $(X,Y)$ to $(Y,Y)$.

Suppose a run of $H+4$ positive signs exists. By the lemma it can use
at most eight consecutive positions in the second range. This range
has length $H/2\ge16$, so it separates successive first halves. The run
must meet exactly one first half. Indeed the entire gap between first
halves has length $H$, and crossing it is impossible. If the run extends
on both sides of the chosen first half it contains all of it. Otherwise
at most $H/2+8$ terms lie outside. Thus there are at least $H/2-4\ge12$
consecutive matches $X(z+t)=X(t)$ in that half. By
Lemma~\ref{lem:matches}, $z\equiv0\pmod4$.

\newpage
\sect{The three extra terms}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:exact}]
Keep the first half located in the preceding section, and now let $j$
run over all integers for which $Pz+jE$ is nonnegative.

\emph{Right endpoint.} At $j=H,H+1$ the factors $X(j-H)$ in
\eqref{eq:halves} are both positive. The factors $Y(z+H)$ and
$Y(z+H+1)$ are opposite since $z+H$ is even. At most one more term
can be included on the right.

\emph{Left endpoint.} To include three terms on the left requires
$z\ge4$. Write $z=4v+4$. The decompositions at $j=-2,-3$ have the
following high and low parts, where $1^a$ denotes $a$ successive ones.
\[
\begin{array}{ccll}
\toprule
 j & \lfloor(Pz+jE)/P\rfloor & \text{low }m\text{ digits}
                         & X(Pz+jE)\\
\midrule
 -2 &4v+1& 1^{m-1}0  & X(v)(-1)^{\lfloor m/2\rfloor}\\
 -3 &4v  & 1^{m-2}01 & X(v)(-1)^{\lfloor(m-2)/2\rfloor}\\
\bottomrule
\end{array}
\]
In the first line the last high bit joins the low run. In the second
line the trailing one is isolated. The signs are opposite. Hence at
most two terms can be added on the left. This contradicts the proposed
length $H+4$.

\emph{Attainment.} Put $b=2\lfloor m/2\rfloor+2$ and $z=2^b$.
For $0\le j<H$ the binary digits of $z$ and $j$ in $z+j$ are
separated by a zero, so $X(z+j)=X(j)$. For $j=H$,
$Y(z+H)=X((z+H)/2)=+1$, since the two set bits are separated.
For $j=-1$ the high part is $z-2$ and the low word is $1^m$.
For $j=-2$ the high part is $z-3$ and the low word is $1^{m-1}0$.
The exponents of $-1$ are respectively
\[
 \lfloor(b-1)/2\rfloor+\lfloor m/2\rfloor,\qquad
 \lfloor(b-2)/2\rfloor+\lfloor m/2\rfloor .
\]
Both are even. Thus $j=-2,-1,\ldots,H$ gives exactly $H+3$ letters
$a$ at indices $2(Pz+jE)$, as required.
\end{proof}

\lbl{Example}For $n=7$ one has $P=64$, $z=256$ and $E=65$. The
$35$ terms starting at $32508$ with difference $130$ are all $a$.
The endpoint argument rules out $36$ terms at any start.

\newpage
\sect{A bound for every difference in the example}
Here we verify the finiteness hypothesis in Theorem~\ref{thm:up}
directly, with an explicit constant. Write $W(t)=(X(t),Y(t))$ and
$\Delta(C)=(C,C)$ for a sign $C$. Opposite pairs stay opposite on
appending the same binary suffix, by~\eqref{eq:sign}.

\begin{lemma}\label{lem:opp}
For every positive odd $h$, each interval of $33$ consecutive
nonnegative integers contains $t$ such that $W(t+h)=-W(t)$.
\end{lemma}
\begin{proof}
We may exchange the two intervals being compared and use a signed
shift, so the shift is $1$ or $5$ modulo $8$. For $i=0,2,3,4,6$,
respectively, $W(8s+i)$ is $\Delta$ applied to
\[
                  X(s),\quad X(s),\quad -X(s),\quad Y(s),\quad -X(s).
\]
These identities follow by applying~\eqref{eq:sign} three times.

For a shift $8v+5$, use two positions $8s+3$ and $8s+6$ inside the
interval. Their source values agree and their targets are at offsets
$0$ and $3$ of block $s+v+1$, with opposite values.

For a shift $8v+1$, take $8s+2$ and $8s+3$ with $s+v\equiv1\pmod4$.
The required start is one residue modulo $32$, so both positions fit
in the interval. Their source values are opposite. The targets have
offsets $3,4$ of block $s+v$ and agree because
$Y(4j+1)=-X(4j+1)$. In each case at least one comparison gives
opposite pairs.
\end{proof}

\begin{corollary}
For $d=2^\nu h$ with $h$ odd, put $Q=2^{\lceil\log_2 h\rceil}$. Then
$\A(d)\le Q+64$ for the six-letter word.
\end{corollary}
\begin{proof}
Suppose $Q+65$ terms are monochromatic. Their low $\nu$ bits are fixed.
After deleting those bits write the indices as $x_i=x_0+ih$. The
$65$ block indices $\lfloor x_i/Q\rfloor$, $0\le i\le64$, visit at
least $33$ consecutive values, since $Q/2<h\le Q$. By the lemma one
such value $t$ has $W(t+h)=-W(t)$. Take its index $i$. The integers
$x_i$ and $x_{i+Q}$ have identical residues modulo $Q$ and block
indices $t,t+h$. Appending their common low bits and then the original
$\nu$ bits preserves opposition. The two original letters therefore
have opposite $X$ signs, a contradiction.
\end{proof}

\newpage
\sect{Independent finite checks}
The first verification program evaluates the exact
maximum for one step at a time. It uses the substitution itself,
without the signs or the endpoint argument. Starting from each seed, it
closes the set of legal letter pairs under substitution. Both seeds give
the same fourteen pairs.

For a block of length $B=2^j$ generated from one letter, sample each
residue modulo $d$. Store the sample length, first and last letters,
constant prefix and suffix lengths, and the longest constant run.
When concatenating two blocks, residue $i$ in the first continues at
residue $i-B$ in the second. A run crossing the boundary is precisely
the join of a suffix and a prefix with matching letters. This computes
the summaries recursively.

Let $M$ be the largest run in the two-block words from all legal pairs
at level $j$. Every such pair occurs, so $\A(d)\ge M$. Once $Md\le B$,
a progression of $M+1$ terms would have span at most $B$ and hence fit
in two consecutive aligned blocks. This certifies $\A(d)=M$ globally.

\begin{center}
\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
$n$&0&1&2&3&4&5&6&7\\
$\A(2^n+2)$&2&5&4&8&7&11&19&35\\
\midrule
$n$&8&9&10&11&12&13&14&\\
$\A(2^n+2)$&67&131&259&515&1027&2051&4099&\\
\bottomrule
\end{tabular}
\end{center}

In particular the formula also holds for $4\le n\le6$ by these finite
checks. It fails at $n=3$. The proof for $n\ge7$ uses no computation.

The second program directly materializes blocks for
$d=1,\ldots,66$, checks the local sign restrictions on all legal
windows, and tests Lemma~\ref{lem:spread} on $18{,}954$ parameter
choices across $1{,}065$ small transition tables. These finite tests
do not establish the lemma for general automata.

\medskip
{\small\noindent\textbf{Acknowledgment.} AI tools, including Astra, were used for computation and drafting of the paper.\par}


\begin{thebibliography}{9}
\bibitem{Aedo}
I. Aedo, U. Grimm, N. Ma\~nibo, Y. Nagai and P. Staynova,
\emph{Monochromatic arithmetic progressions in automatic sequences with
group structure}, J. Combin. Theory Ser. A \textbf{203} (2024), 105831.
\href{https://arxiv.org/abs/2302.12908}{arXiv:2302.12908}.
\bibitem{BKM}
J. Byszewski, J. Konieczny and C. M\"ullner,
\emph{Gowers norms for automatic sequences},
Discrete Analysis (2023), Paper No.~4.
\href{https://arxiv.org/abs/2002.09509}{arXiv:2002.09509}.
\bibitem{Davis}
C. Davis (collection), prepared by OpenAI Codex,
\emph{Cohen's logarithmic question on monochromatic progressions},
\href{https://itsdavis.com/solved-conjectures/results/erdos-187-cohen/}
{online proof and verification record}, 2026.
See also \href{https://www.erdosproblems.com/187}{Erd\H{o}s problem~187}.
\bibitem{Sob}
B. Sobolewski, \emph{On monochromatic arithmetic progressions in binary
words associated with pattern sequences}, Theoret. Comput. Sci.
\textbf{1018} (2024), 114815.
\href{https://arxiv.org/abs/2204.05287}{arXiv:2204.05287}.
\end{thebibliography}
\end{document}